\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype,enumerate,tikz,flafter}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{hyperref}
\definecolor{linkblue}{HTML}{174568}
\hypersetup{colorlinks=true,allcolors=linkblue,
  pdftitle={Maximal Closed Repeats in de Bruijn Sequences},
  pdfauthor={Shunsuke Inenaga},
  pdfkeywords={maximal closed repeats, maximal closed substrings, de Bruijn sequences, Lyndon words, feedback shift registers}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\title{Maximal Closed Repeats in de Bruijn Sequences}
\author{Shunsuke Inenaga\\[.3em]
  \normalsize Department of Informatics, Kyushu University, Japan}
\date{}

\newcommand{\Nnp}{N_{\mathrm{np}}}
\newcommand{\per}{\operatorname{per}}
\newcommand{\bits}{\{0,1\}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\poly}{\operatorname{poly}}
\definecolor{dbblue}{HTML}{145679}
\definecolor{dbrust}{HTML}{993D16}

\begin{document}
\maketitle
\begin{abstract}
A non-empty string is closed if it has length one or has a non-empty
proper prefix that occurs exactly twice in the string, as its prefix and
suffix. An occurrence of a closed substring is a maximal closed substring
(MCS) if it cannot be extended by one character to the left or to the
right while preserving closedness. We call an MCS of length at least
two a maximal closed repeat (MCR). A string of length $n$ contains
$O(n\log n)$ MCRs [TCS 2026, Badkobeh et~al.], and a uniformly random
binary string of length $n$ contains $\Theta(n\log n)$ MCRs in
expectation [arXiv 2024, Kosolobov].

A binary de Bruijn cycle of order $k$ is a cyclic string of length
$n=2^k$ in which every binary string of length $k$ occurs exactly once.
Reading the cycle once from any starting position gives a linear string
called a de Bruijn sequence. The $n$ choices of starting position give
the $n$ rotations of the cycle.

In this paper, we show that the minimum and maximum numbers of MCRs
among binary de Bruijn sequences of order $k$ are $\Theta(n\log\log n)$
and $\Theta(n\log n)$, respectively. Moreover, for every integer $m$
between the minimum and the maximum, there exists a binary de Bruijn
cycle of order $k$ whose rotations all have $m+O(n)$ MCRs.
Thus, every intermediate asymptotic order is attained.

Up to constant factors, the lexicographically smallest de Bruijn sequence
attains the minimum, whereas almost all de Bruijn sequences attain the
maximum. We give a deterministic $O(n)$-time construction attaining the
latter bound, matching the randomized time bound implicit in Kosolobov's
result.
\end{abstract}

\section{Introduction}\label{sec:intro}

A \emph{run} is a substring whose length is at least twice its smallest
period and which cannot be extended in either direction while preserving
this period. Badkobeh et al.~\cite{badkobeh2022mcs,badkobeh2026mcs}
introduced \emph{maximal closed substrings} (MCSs), which generalize runs.

A \emph{border} of a string $W$ is a non-empty proper prefix of $W$
that is also a suffix of $W$. We say that $W$ is \emph{closed} if
$|W|=1$ or one of its borders occurs exactly twice in $W$.
An occurrence of a closed substring of a string $T$ is an MCS if no
one-character extension to the left or right in $T$ is closed. We call
an MCS of length at least two a \emph{maximal closed repeat} (MCR).
We count equal substrings at different positions separately.
The numbers of MCSs and MCRs in $T$ differ by at most $|T|$.

Badkobeh et al.~\cite{badkobeh2026mcs} showed that a string of length
$n$ contains $O(n\log n)$ MCSs.\footnote{They also gave an
$O(n\log n)$-time algorithm for finding all MCSs. Subsequent work
includes online computation~\cite{shibata2026online}, compact enumeration
on run-length encoded strings~\cite{umezaki2026rle}, output-sensitive
enumeration in linear space~\cite{fischer2026output}, and substring
queries~\cite{faro2026internal}.}
This bound is tight even for binary strings. Indeed,
Kosolobov~\cite{kosolobov2024closed} showed that a uniformly random
binary string of length $n$ has $\Theta(n\log n)$ MCRs in expectation.
In contrast, the number of MCSs in a Fibonacci word is linear in its
length~\cite{jain2026closed}.

\paragraph*{Our results.}
We give tight bounds on the minimum and maximum numbers of MCRs
among binary de Bruijn sequences of order $k$ and length $n=2^k$.

Let $N(T)$ denote the number of MCRs in $T$ and $\Nnp(T)$ the number
of \emph{non-periodic} MCRs, i.e., those whose length is less than
twice their smallest period.

\begin{theorem}\label{thm:main}
Let $S$ range over all binary de Bruijn sequences of order $k$.
For each $Q\in\{N,\Nnp\}$ we have
\[
 \min_S Q(S)=\Theta(n\log k)\qquad\text{and}\qquad
 \max_S Q(S)=\Theta(nk).
\]
For every integer $m$ with $\min_S N(S)\le m\le\max_S N(S)$, there is
a binary de Bruijn cycle of order $k$ such that every rotation $T$
satisfies $|N(T)-m|=O(n)$ and $|\Nnp(T)-m|=O(n)$.
The constants are independent of $k$ and $m$.
\end{theorem}

Since $k=\log_2 n$, the minimum number of MCRs is $\Theta(n\log\log n)$
and the maximum is $\Theta(n\log n)$. The maximum asymptotically matches
the upper bound of Badkobeh et al.~\cite{badkobeh2026mcs} for arbitrary
strings of length $n$. The minimum is superlinear, so the additive
error $O(n)$ is $o(m)$ throughout the range. Thus, every intermediate
asymptotic order is attained.

We also give a deterministic $O(n)$-time algorithm for constructing
a binary de Bruijn sequence attaining the maximum up to a constant factor
(Theorem~\ref{thm:explicit}). This matches the time bound for unrestricted
binary strings, where random sampling suffices. Indeed, Kosolobov's
expectation bound and the general upper bound imply that $n$ independent
fair bits yield $\Omega(n\log n)$ MCRs with constant probability.

\paragraph*{Our approach.}
We group MCRs by the length $b$ of their longest border $X$.
Each MCR spans two consecutive occurrences of $X$, meaning that no
occurrence of $X$ starts strictly between them. Such a pair gives an MCR
if and only if the two occurrences cannot be extended together by the
same character in either direction (Lemma~\ref{lem:pairs}).
For fixed $b$, the starting position determines $X$ and its next
occurrence, so at most $n$ MCRs have this border length.

Kosolobov~\cite{kosolobov2024closed} conditions on the position of the
next occurrence of $X$ in a random string. Within a window, we count pairs with
mismatches on both sides and use triples to exclude pairs with an
intervening occurrence.
For each sufficiently large $b$, we choose a window length at most
$2^b$. In a constant fraction of all binary windows of this length,
a non-periodic MCR with longest border of length $b$ starts at a
fixed position (Lemma~\ref{lem:window}). Both mismatches lie inside
the window, so the MCR persists wherever the window occurs.

When $2^b\le k$, all windows of the chosen length occur equally often
in every de Bruijn cycle. Thus $\Theta(\log k)$ border lengths each contribute $\Omega(n)$
MCRs in every rotation.
The lexicographically smallest sequence is a concatenation of Lyndon
words in sorted order. Those with a given prefix form an interval,
which lets us bound the remaining contribution by $O(n\log k)$.

To obtain $\Theta(nk)$ MCRs, we find $\Omega(n)$ MCRs for each of
$\Theta(k)$ border lengths using windows much longer than $k$.
In the random case, we count pairs over all cycles of a random feedback
shift register and then condition on having a single cycle. For the
deterministic construction, we use a linear feedback shift register,
exploiting the fact that we need independence only among the bits in
each comparison of two or three substrings.

Finally, we transform a sequence attaining the minimum into one
attaining the maximum by rotations and cross-joins. A cross-join reorders four substrings.
Either operation changes the count by $O(n)$ (Lemma~\ref{lem:gap}),
so the first count to reach or exceed $m$ is within $O(n)$ of $m$.
Appendix~\ref{app:compression} discusses the compressibility of the
two constructions and their repetitions.

\newpage
\section{Preliminaries and a counting lemma}\label{sec:prelim}

\subsection{Strings and maximal closed repeats}\label{sec:pairs}

Let $T$ be a binary string of length $n\ge 1$. For $1\le i\le j\le n$,
$[i..j]$ denotes the set of integers from $i$ to $j$, $T[i]$ the $i$th
character of $T$, and $T[i..j]$ the substring from position $i$ to
position $j$. If $T[i..j]=X$, then $X$ occurs at $i$. Occurrences may
overlap. All logarithms are to base two.

In a cyclic string $C$, position $1$ follows position $|C|$.
A string $X$ occurs at $i$ in $C$ if the $|X|$ characters read from
$i$ form $X$. A binary \emph{de Bruijn cycle} $C$ of order $k$ is a
cyclic string of length $n=2^k$ in which each binary string of length
$k$ occurs exactly once. Thus each binary string of length $b$,
$1\le b\le k$, occurs $2^{k-b}$ times in $C$.
Reading $C$ once from any position gives a linear string
$T$ called a \emph{de Bruijn sequence}. The \emph{rotations} of $C$
are the $n$ strings $YX$ with $T=XY$, including $T$ itself.
We count MCRs in $T$ without appending its first $k-1$ characters.

For a string $W$, an integer $p$ with $1\le p\le |W|$ is a
\emph{period} of $W$ if $W[t]=W[t+p]$ for all $1\le t\le |W|-p$.
We denote the smallest period of $W$ by $\per(W)$. A closed substring
$T[s..t]$ is \emph{left-maximal} if $s=1$ or $T[s-1..t]$ is
not closed. It is \emph{right-maximal} if $t=n$ or $T[s..t+1]$
is not closed. An MCS is both left-maximal and right-maximal.

We recall the characterization of MCRs by consecutive occurrences of
their longest borders~\cite{kosolobov2024closed,shibata2026online,umezaki2026rle}.
Let $i<j$ be the starting positions of two consecutive occurrences of
a non-empty string $X$ in $T$, and let $b=|X|$ and $d=j-i$.
We call $(X,i,j)$ a \emph{valid pair} if both of the following
conditions hold.
\begin{align*}
  i=1 &\quad\text{or}\quad T[i-1]\ne T[j-1],\\
  j+b-1=n &\quad\text{or}\quad T[i+b]\ne T[j+b].
\end{align*}
These are the left- and right-maximality conditions, respectively.

\begin{lemma}[Umezaki et~al.~\cite{umezaki2026rle}]\label{lem:pairs}
There is a one-to-one correspondence between valid pairs $(X,i,j)$
and MCRs $W=T[i..j+b-1]$. Moreover, $X$ is the longest border of
$W$, $\per(W)=d$, and $W$ is non-periodic if and only if $d>b$.
\end{lemma}

For a valid pair $(X,i,j)$, Kosolobov's closed repeat~\cite{kosolobov2024closed}
is the first occurrence $T[i..i+b-1]$, and the corresponding MCR is
$T[i..j+b-1]$.

Consider the following de Bruijn sequences of order four.
\[
 T_1=\mathtt{0000\underline{10}01\underline{10}101111},
 \qquad T_2=\mathtt{0000111\underline{10}1\underline{10}0101}.
\]
Figure~\ref{fig:valid} compares the first two occurrences of $10$ in each
sequence. In $T_1$, the valid pair $(\mathtt{10},5,9)$ gives the closed
repeat $T_1[5..6]$ and the MCR $T_1[5..10]=100110$. In $T_2$, the pair
$(\mathtt{10},8,11)$ fails the left-maximality condition since both
occurrences are preceded by $1$. The two sequences have $11$ and $12$
MCRs, respectively.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=.67cm,y=.61cm,font=\small,
    bit/.style={font=\ttfamily\large},
    index/.style={font=\footnotesize,text=black!68}]
 \foreach \row/\name/\start/\second/\bitsrow/\desc in {
    0/1/4/5/{0,1,0,0,1,1,0,1}/{MCR},
    -2.65/2/7/4/{1,1,0,1,1,0,0}/{extends to the left}}{
  \begin{scope}[shift={(0,\row)}]
   \node[anchor=east] at (-.16,0) {$T_{\name}$};
   \foreach \a in {1,\second}
     \filldraw[draw=dbblue,thick,fill=dbblue!9]
       (\a,-.43) rectangle ++(2,.86);
   \foreach \c [count=\u from 0] in \bitsrow {
     \node[bit] at (\u+.5,0) {\c};
     \node[index] at (\u+.5,.83) {\number\numexpr\start+\u\relax};
   }
   \draw[semithick] (1,-.58)--(1,-.78)--(\second+2,-.78)--(\second+2,-.58);
   \node[font=\footnotesize] at ({(\second+3)/2},-1.15) {\desc};
  \end{scope}
 }
 \foreach \p in {0,3} \draw[very thick,dbrust] (\p+.19,-3)--(\p+.81,-3);
 \node at (11.15,.83) {Preceding bits};
 \node at (16.65,.83) {Following bits};
 \node at (11.15,0) {$T_1[4]\ne T_1[8]$};
 \node at (16.65,0) {$T_1[7]\ne T_1[11]$};
 \node[text=dbrust] at (11.15,-2.65) {$T_2[7]=T_2[10]$};
 \node at (16.65,-2.65) {$T_2[10]\ne T_2[13]$};
\end{tikzpicture}
\caption{The first two occurrences of $10$ are boxed. In $T_1$ they
determine the MCR $100110$. In $T_2$ the underlined bits extend both
occurrences to $110$, so $110110$ is closed.}\label{fig:valid}
\end{figure}

For fixed $i$ and $b$, both $X=T[i..i+b-1]$ and the starting position
$j$ of its next occurrence, if any, are uniquely determined. Thus, by
Lemma~\ref{lem:pairs}, at most one MCR starting at $i$ has a longest
border of length $b$. Conversely, each MCR determines a unique $(i,b)$.
We can therefore sum over $i$ and $b$ without duplication. In a de Bruijn
sequence of order $k$, no substring of length $k$ occurs twice.
Hence $b<k$ and $N(T)\le n(k-1)$.

Every periodic MCR is a run~\cite{badkobeh2026mcs}. Indeed, extending
it while preserving its smallest period would violate one of the two
maximality conditions in Lemma~\ref{lem:pairs}. Since a string of length $n$
contains fewer than $n$
runs~\cite{bannai2017runs}, we also have
\begin{equation}\label{eq:runs}
 0\le N(T)-\Nnp(T)<n.
\end{equation}

\subsection{MCRs crossing a given gap}\label{sec:pieces}

An occurrence $T[i..j]$ crosses the gap between positions $t$ and $t+1$
if $i\le t<j$. Faro et al.~\cite{faro2026internal} showed that the
number of MCSs crossing a given gap in a string of length $n$ is $O(n)$. We
adapt their
argument to count only MCRs with short borders. The resulting bound is
independent of the length of the string. We use it to compare rotations
of a string and, in Appendix~\ref{app:compression}, to count MCRs
crossing a boundary between consecutive copies of a string.

\begin{lemma}\label{lem:gap}
For any gap in a binary string, the number of MCRs that cross the gap
and have a longest border of length less than $k$ is at most
$\sum_{b=1}^{k-1}(2(b-1)+2^b)=O(2^k)$.

If two binary de Bruijn sequences of order $k$ can be obtained
from one another by permuting a constant number of substrings in a
partition, their MCR counts differ by $O(n)$. The same holds for
non-periodic MCRs.
\end{lemma}
\begin{proof}
Fix a border length $b$. Figure~\ref{fig:gap} illustrates the two cases
for $b=2$. First suppose that an occurrence of the longest border
crosses the gap, as in (a). At most $b-1$ occurrences of substrings of
length $b$ cross the gap. Each belongs to at most two valid pairs,
one with the previous occurrence and one with the next. This gives at
most $2(b-1)$ pairs. In case (b), the MCR
crosses the gap but neither occurrence of its longest border $X$ does.
The two occurrences must be the last one to the left and the first one
to the right of the gap. Thus there is at most one such pair
for each of the $2^b$ possible strings $X$.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=.68cm,y=.6cm,font=\small]
 \foreach \p in {4,...,12}
   \node[font=\footnotesize,text=black!68] at (\p+.5,.83) {\p};
 \foreach \row/\caseid/\word/\first/\second/\last in {
    0/a/01/7/10/11,-2.15/b/10/5/9/10}{
   \begin{scope}[shift={(0,\row)}]
    \node[anchor=east] at (3.7,0) {(\caseid)\quad $X=\mathtt{\word}$};
    \foreach \a in {\first,\second}
      \filldraw[draw=dbblue,thick,fill=dbblue!9]
        (\a,-.43) rectangle ++(2,.86);
    \foreach \c [count=\u from 4] in {0,1,0,0,1,1,0,1,0}
      \node[font=\ttfamily\large] at (\u+.5,0) {\c};
    \draw[semithick] (\first,-.56)--(\first,-.78)--(\last+1,-.78)--(\last+1,-.56);
    \node[anchor=west] at (13.5,0) {MCR $T_1[\first..\last]$};
   \end{scope}
 }
 \draw[densely dashed,thick,dbrust] (8,1.1)--(8,-3.16);
\end{tikzpicture}
\caption{Two MCRs of $T_1$ crossing the gap after position $7$. In (a) the
first boxed $01$ crosses the gap. In (b) the boxes mark the last $10$
on the left and the first $10$ on the right.}\label{fig:gap}
\end{figure}

For the second statement, consider the partition in either order.
By the first statement, $O(n)$ MCRs cross a boundary. At most $2n$
MCRs contained in any one part start or end at its endpoints.
Every other MCR lies entirely inside a part, together with the
characters immediately preceding and following it. Thus it remains an
MCR with the same smallest period after the permutation.
\end{proof}

In particular, any two rotations of the same de Bruijn cycle have
the form $XY$ and $YX$. Thus their MCR counts differ by $O(n)$,
as do their non-periodic MCR counts.

\subsection{Counting valid pairs in a short substring}\label{sec:local}

Fix a position $i$ and a border length $b\ge8$. We look for the next
occurrence of $X=T[i..i+b-1]$ at a distance $d$ in the range $J_b$
defined below. Let
\[
 R_b=2^{b-3},\qquad J_b=[2b+1..2b+R_b],\qquad
 \ell_b=3b+R_b+2\le 2^b.
\]
Suppose $2\le i\le n-3b-R_b$. The \emph{window} $T[i-1..i+3b+R_b]$
of length $\ell_b$ contains, for every $d\in J_b$, the length-$b$
substrings starting at $i$ and $i+d$ and the characters preceding
and following them. Let $G_{i,b}=1$ if
$(X,i,i+d)$ is a valid pair for some $d\in J_b$, and $G_{i,b}=0$
otherwise. Since $d>b$, such a pair gives a non-periodic MCR by
Lemma~\ref{lem:pairs}.

For $d\in J_b$, let $A_d$ be the event that $X$ occurs at $i+d$ and
both character comparisons in the definition of a valid pair give a
mismatch (Figure~\ref{fig:pair}). The two occurrences need not
be consecutive. For $1\le e<d$, let $H_{e,d}$ be the event that $X$
occurs at both $i+e$ and $i+d$, regardless of maximality.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.67cm,y=.56cm, font=\small]
 \draw[thin,gray] (0,0) rectangle (16,1);
 \foreach \x in {1,10}{
   \filldraw[fill=dbblue!10,draw=dbblue] (\x,0) rectangle ++(3,1);
   \node[text=dbblue] at (\x+1.5,.5) {$X$};
 }
 \foreach \x/\lab in {0/u,4/v,9/{\bar u},13/{\bar v}}{
   \filldraw[draw=dbrust,fill=dbrust!8] (\x,0) rectangle ++(1,1);
   \node[text=dbrust] at (\x+.5,.5) {$\lab$};
 }
 \node at (7,.5) {$\cdots$};
 \node at (15,.5) {$\cdots$};
 \draw[<->] (1,1.45) -- node[above] {$d\in J_b$} (10,1.45);
 \draw[<-] (1,-.08)--(1,-.58) node[below] {$i$};
 \draw[<-] (10,-.08)--(10,-.58) node[below] {$i+d$};
 \node[anchor=west] at (10.6,1.8) {\footnotesize $|X|=b$};
\end{tikzpicture}
\caption{The event $A_d$. The bar over a bit denotes its complement.
An occurrence of $X$ starting strictly between $i$ and $i+d$ would
prevent the two occurrences from forming a valid pair, even if it
overlapped one of them.}\label{fig:pair}
\end{figure}

\begin{lemma}\label{lem:window}
If the bits of the window are independent and uniform, then
$\Pr(G_{i,b}=1)\ge\eta$, where $\eta=1/64$. It suffices that for
each event $A_d$ or $H_{e,d}$ separately, the bits at the distinct
positions defining the event are independent and uniform.
\end{lemma}
\begin{proof}
Suppose $A_d$ holds. If the two occurrences are not consecutive, then
$H_{e,d}$ holds for at least one $e$ with $1\le e<d$. On the other
hand, there is at most one $d$ for which the two occurrences form a
valid pair. Hence, denoting the indicator of an event $A$ by $\ind[A]$,
we have
\begin{equation}\label{eq:test}
 G_{i,b}\ \ge\
 \sum_{d\in J_b}\ind[A_d]
  -\sum_{d\in J_b}\sum_{e=1}^{d-1}\ind[H_{e,d}].
\end{equation}

Since $d>2b$, the two length-$(b+2)$ substrings starting at $i-1$ and
$i+d-1$ do not overlap. Thus $\Pr(A_d)=2^{-b-2}$. We show that
$\Pr(H_{e,d})=2^{-2b}$ even if two of the three occurrences overlap.
For two length-$b$ substrings at distance $p<b$ to be equal, their
union of length $b+p$ must have period $p$. The first $p$ bits can be
chosen arbitrarily and determine the remaining $b$ bits. Thus the
probability of equality is $2^{-b}$, as in the non-overlapping case.
Since $d>2b$, the middle substring can overlap at most one of the other
two. We first compare the two that overlap, or any two if none overlap.
The third substring is disjoint from both and agrees with them with
probability $2^{-b}$.

Let $R=R_b$. Then $\sum_{d\in J_b}(d-1)=2bR+R(R-1)/2$.
Taking expectations in~\eqref{eq:test}, we obtain
\[
 \Pr(G_{i,b}=1)\ge
 \frac{R}{4\cdot 2^b}
 -\frac{2bR+R(R-1)/2}{2^{2b}}
 =\frac{3}{128}-\frac{4b-1}{16\cdot 2^b}\ge\frac1{64}.
\]
The last inequality follows since $(4b-1)/2^b$ decreases for $b\ge8$.
The calculation uses only the probability of each individual event.
\end{proof}

Let $C$ be a binary cycle of length $n=2^k$. For $8\le b\le k$, let
$W_b(C)$ count the positions $i$ for which $G_{i,b}=1$ when we read the
window cyclically, starting just before $i$. Let $T$ be any rotation of $C$.
At most $\ell_b$ windows wrap around from the end of $T$ to its
beginning. All other windows preserve both character comparisons and
the absence of an intervening occurrence. Thus each remaining pair
gives an MCR in $T$ by Lemma~\ref{lem:pairs}.
Distinct choices of $(i,b)$ give distinct MCRs. Since
$\sum_{b=8}^B\ell_b<2^{B+1}$, for $8\le B\le k$ we have
\begin{equation}\label{eq:rotations}
 \Nnp(T)\ge\sum_{b=8}^{B} W_b(C)-2^{B+1}.
\end{equation}
Hence a lower bound on the sum of the $W_b(C)$ gives a lower bound on
the number of non-periodic MCRs in every rotation of $C$.

\section{The minimum number of MCRs in binary de Bruijn sequences}\label{sec:low}

We first apply Lemma~\ref{lem:window} to all binary de Bruijn cycles.
We then show that the resulting lower bound is tight for the
lexicographically smallest de Bruijn sequence.

A \emph{Lyndon word} is a non-empty string that is lexicographically
smaller than $YX$ for every factorization $XY$ of the word into
two non-empty strings. Let $F_k$ be the
concatenation, in increasing lexicographic order, of all binary Lyndon
words whose lengths divide $k$. This is the Fredricksen--Kessler--Maiorana
(FKM) construction of a de Bruijn sequence of order $k$~\cite{fm}.
The resulting sequence $F_k$ is the lexicographically smallest
de Bruijn sequence of order $k$~\cite{moreno2015minimal}. It can be computed
in $O(n)$
time~\cite{rsw}. We call the Lyndon words in this concatenation
\emph{blocks}. For example, $F_4=0\mid0001\mid0011\mid01\mid0111\mid1$
is the string $T_1$ in Section~\ref{sec:pairs}.

\begin{theorem}\label{thm:least}
For every binary de Bruijn sequence $T$ of order $k$,
$\Nnp(T)=\Omega(n\log k)$. For every rotation $T$ of $F_k$,
$N(T)=O(n\log k)$.
\end{theorem}
\begin{proof}
Let $C$ be the cycle represented by $T$ and assume $k$ is sufficiently
large. For $8\le b\le\lfloor\log k\rfloor$ we have $\ell_b\le
2^b\le k$.
Each binary string of length $\ell_b$ occurs exactly $2^{k-\ell_b}$
times in $C$. Hence the fraction $W_b(C)/n$ equals the probability in
Lemma~\ref{lem:window}, and thus is at least $\eta$. By~\eqref{eq:rotations},
$\Nnp(T)\ge\eta n(\lfloor\log k\rfloor-7)-2k=\Omega(n\log k)$.

We next prove the upper bound. By Lemma~\ref{lem:gap}, it suffices to
consider $F_k$ itself. For each string $X$ of length $1\le b<k$, consider
the list of \emph{ending positions} of its occurrences in increasing
order. We count consecutive pairs satisfying the right-maximality
condition. By Lemma~\ref{lem:pairs} this gives an upper bound on the
number of MCRs. Unless an occurrence ends at the last position of a block,
its following character is in the block where it ends, even if it starts
in an earlier block.

\paragraph*{Exceptional positions.}
Let $h=\lceil5\log k\rceil$ and assume $2h<k$. The lengths $b<h$ and
$k-h<b<k$ contribute $O(nh)$ pairs in total, since each length
contributes at most $n$ pairs. For $h\le b\le k-h$, we call an ending
position exceptional in any of the following cases.
\begin{enumerate}[(i)]
\item The block containing it is shorter than $k$. Since every proper
divisor of $k$ is at most $k/2$, there are at most
$\sum_{j\le k/2}j2^j=O(k\sqrt n)$ such positions.
\item The block has length $k$ and contains two equal substrings of
length $h$. For two fixed starting positions there are $2^{k-h}$
possible binary strings of length $k$ with this equality, even for
overlapping occurrences, by the proof of Lemma~\ref{lem:window}.
Since the blocks are distinct, at most $k\binom{k}{2}2^{k-h}$
positions satisfy this condition.
\item The block has length $k$ and the position within the block,
numbered from one, lies outside $[h..k-h]$. There are at most $2hn/k$
such positions.
\end{enumerate}
For fixed $b$, each ending position belongs to at most two consecutive
pairs. Summing over $b$, the number of pairs with at least one
exceptional position is $O(k^2\sqrt n+nk^4/2^h+nh)=O(nh)$.
We retain these positions in the lists when considering consecutive
occurrences below.

\paragraph*{Counting the remaining pairs.}
Fix a pair of consecutive occurrences of $X$ satisfying the right-maximality
condition, with neither ending position exceptional. Let $r$ and $s$ be
their ending positions within their respective blocks, ordered so that
$r\le s$ regardless of which occurrence comes first in $F_k$. In case
of a tie, assign $r$ to the first occurrence. Let $P$ be the prefix of length
$r+1$ of the block
corresponding to $r$. We claim that the block corresponding to $s$
does not begin with $P$.

Suppose to the contrary that it begins with $P$. If $r=s$, the
two occurrences are followed by the same character $P[r+1]$, contrary
to right-maximality. If $r<s$, the suffix of $X$ of length $h$ occurs
twice in the latter block, ending at $r$ and $s$. Both occurrences lie
in this block since $r,s\ge h$. This contradicts the exclusion of
case~(ii).

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.295cm,y=.61cm, font=\small]
\foreach \w [count=\p from 0] in {0,0,1,0,1,1,0,0,1,1,0,1,0,0,1,0,1,1,0,0,1,1,1,1,0,0,1,0,1,1,0,1,0,0,1,1}{
 \node[font=\ttfamily\small] at ({\p+.5},0) {\w};
}
\foreach \x in {0,12,24,36} \draw[gray] (\x,-.44)--(\x,.45);
\foreach \x in {11,23}{
 \draw[thick,dbblue] (\x,-.48) rectangle ++(8,.96);
 \node[text=dbblue] at (\x+4,-.93) {$X$};
 \draw[very thick,dbrust] (\x+8.09,-.43)--(\x+8.91,-.43);
}
\foreach \x in {0,12}{
 \draw[densely dashed,thick] (\x,.65)--(\x,.90)--(\x+8,.90)--(\x+8,.65);
 \node at (\x+4,1.32) {$P$};
}
\node at (29.8,1.1) {\footnotesize different prefix};
\end{tikzpicture}
\caption{Three consecutive blocks of $F_{12}$. The two occurrences of
$X=10010110$ starting at positions $3038$ and $3050$ end at position
$7$ of the second and third blocks, respectively. The following
characters are underlined. Only the first two blocks begin with
$P=00101100$. To illustrate the interval argument for $b=8$ and $r=s=7$
at this small order, we take $h=4$ in the figure only.}\label{fig:fkm}
\end{figure}

Fix $b,r,P$, and $X$. Since the blocks are sorted lexicographically,
those beginning with $P$ form a single interval in $F_k$. By the claim,
exactly one of the two occurrences ends in this interval. In the list
of ending positions of all occurrences of $X$, at most two consecutive
pairs satisfy this condition, one at each boundary of the interval.
Figure~\ref{fig:fkm} illustrates the case of the right boundary.

It remains to bound the number of choices of $P$ and $X$ for given
$b$ and $r$. The last $\min\{r,b\}$ characters of $P[1..r]$ and $X$
coincide. In particular, if $b>r$, $P[1..r]$ is a suffix of $X$, even
though the occurrence of $X$ starts in an earlier block. Hence there
are at most $2^{r+1+b-\min\{r,b\}}=2^{\max\{r,b\}+1}$ choices.
Since $b,r\le k-h$, summing over $b$ and $r$ gives at most
$4k^2 2^{k-h}=O(n)$ remaining pairs. Together with the $O(nh)$ pairs
counted above, this gives $N(F_k)=O(n\log k)$.
\end{proof}

Among binary de Bruijn sequences of order $k$, $F_k$ attains the
minimum MCR count up to a constant factor. It need not attain the
exact minimum. For instance,
$F_4=T_1$ has $11$ MCRs, while its rotation $T_1[9..16]T_1[1..8]$
has $10$.

\section{The number of MCRs in a random de Bruijn sequence}\label{sec:random}

In the proof of Theorem~\ref{thm:least} we used the fact that all
strings of length $\ell_b\le k$ occur equally often in the cycle. To obtain
$\Omega(nk)$ MCRs it suffices to find $\Omega(n)$ valid pairs for
each of $\Omega(k)$ border lengths. We show that this holds with high
probability even though the corresponding windows can be much longer
than $k$.

\begin{theorem}\label{thm:random}
Let $C$ be chosen uniformly at random among binary de Bruijn cycles
of order $k$, counting each cycle only once regardless of the starting
position. For any fixed $0<\varepsilon<1$ there is a constant
$a_\varepsilon>0$ such that
\[
 \Pr\bigl(\Nnp(T)\ge a_\varepsilon nk\text{ for every rotation }T\text{ of }C\bigr)
 \ \ge\ 1-\exp\bigl(-\Omega(n^{1-\varepsilon})\bigr).
\]
\end{theorem}

We use the random feedback shift register of Arratia et
al.~\cite{arratia2023feedback}. Each state is a binary string of
length $k$. For every $v\in\bits^{k-1}$, choose a bit $f(v)$
independently and uniformly at random. The successor of a state $av$
is given by
\begin{equation}\label{eq:perm}
 \pi_f(av)=v\bigl(a\mathbin{\oplus} f(v)\bigr)
 \qquad(a\in\bits,\ v\in\bits^{k-1}),
\end{equation}
where $\oplus$ denotes addition modulo two. Since the successors of
$0v$ and $1v$ are $v0$ and $v1$ in some order, $\pi_f$ is a permutation.

If $\pi_f$ consists of a single cycle, reading the first bit of each
successive state gives a de Bruijn cycle. Conversely, the successive
length-$k$ substrings of a de Bruijn cycle determine $f$ uniquely.
Since there are $2^{n/2-k}$ such cycles~\cite{debruijn} and $2^{n/2}$
choices of $f$, the probability that $\pi_f$ consists of a single
cycle is $1/n$. Conditioned on this event, the cycle is uniform.

\begin{proof}[Proof of Theorem~\ref{thm:random}]
We first count valid pairs over all cycles of $\pi_f$. Let
$B=\lfloor\varepsilon k/2\rfloor$. Fix $b$ with $8\le b\le B$ and let
$\ell=\ell_b$. For each starting state, read its $k$ bits and append
the bits given by~\eqref{eq:perm} until we obtain a window of length
$\ell$. If $\ell\le k$, take the prefix of length $\ell$ of the
starting state. Let $Y_b(f)$ be the number of starting states for
which $G_{i,b}=1$, where $i$ is the second position of the window.
If $\pi_f$ consists of a single cycle $C$, then $Y_b(f)=W_b(C)$.

Choose a starting state uniformly at random, independently of $f$.
The probability that $G_{i,b}=1$ is $\E Y_b/n$. To bound it, consider
a string of $\ell$ independent uniform bits. For $\ell>k$, use its first
$k$ bits as the initial state. Whenever we encounter a suffix $v$ of
length $k-1$ for the first time, we can choose $f(v)$ so that the next
bit agrees with the corresponding bit of the string. Each such choice
is independent and uniform, since the next bit has not been read yet.
We choose all unused values of $f$ independently and uniformly.
Thus the two windows agree unless a suffix
$v$ is queried twice. Such a repetition requires two equal length-$(k-1)$
substrings at distinct positions in the random string. By the overlap
argument in Lemma~\ref{lem:window}, this has probability at most
$\binom{\ell}{2}2^{-(k-1)}\le\ell^2/n$. For $\ell\le k$ the window
is already uniform. In either case Lemma~\ref{lem:window} gives
\[
 \frac{\E Y_b}{n}\ge\eta-\frac{\ell^2}{n}
 \ge\eta-n^{\varepsilon-1}\ge 3\eta/4
\]
for sufficiently large $k$, since $\ell\le2^B\le n^{\varepsilon/2}$.

We next bound the change in $Y_b$ when a single bit $f(v)$ is flipped.
Only the successors of $0v$ and $1v$ change. For a window to change,
the original sequence of states must reach one of these two states
before appending the first bit that differs. At any fixed step there
are at most two such starting states, since every power of $\pi_f$
is a permutation. Thus at most $2\ell$ windows change. Applying
McDiarmid's bounded differences inequality~\cite{mcdiarmid} to the
$n/2$ independent bits of $f$, we obtain
\[
 \Pr(Y_b<\eta n/2)
 \le\exp\left(-\frac{2(\eta n/4)^2}{(n/2)(2\ell)^2}\right)
 =\exp\left(-\frac{\eta^2 n}{16\ell^2}\right).
\]

Finally, we take the union bound over $8\le b\le B$ and condition on
$\pi_f$ consisting of a single cycle. Since this conditioning increases
the probability of any event by a factor of at most $n$, the probability
that $W_b(C)<\eta n/2$ for some such $b$ is at most
$kn\exp(-\eta^2 n^{1-\varepsilon}/16)=\exp(-\Omega(n^{1-\varepsilon}))$.
Otherwise, by~\eqref{eq:rotations}, every rotation $T$ of $C$ satisfies
$\Nnp(T)\ge\eta n(B-7)/2-2^{B+1}=\Omega(\varepsilon nk)$.
\end{proof}

\newpage
\section{A deterministic linear-time construction}\label{sec:explicit}

We next construct a de Bruijn cycle whose rotations all have
$\Theta(nk)$ non-periodic MCRs. For $k\ge2$, consider a linear feedback shift register
(LFSR) that generates a binary string by the recurrence
\begin{equation}\label{eq:lfsr}
 s_{j+k}=c_0s_j+c_1s_{j+1}+\cdots+c_{k-1}s_{j+k-1}\pmod 2.
\end{equation}
The state at step $j\ge0$ is $s_j\cdots s_{j+k-1}$. If a period visits
each nonzero state once and omits $0^k$, inserting a zero into the
unique occurrence of $0^{k-1}$ gives a de Bruijn cycle
(Figure~\ref{fig:lfsr}). We show how to choose the coefficients in
linear time so that every rotation has $\Omega(nk)$ non-periodic MCRs.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=.44cm,y=.64cm,font=\small,>=stealth]
 \foreach \x/\statebits in {0/{0,0,0,1},8.5/{0,0,1,0},17/{0,1,0,0},25.5/{1,0,0,1}}{
   \begin{scope}[shift={(\x,0)}]
    \draw[black!45] (0,-.48) rectangle (4,.48);
    \filldraw[draw=dbblue,thick,fill=dbblue!9] (0,-.48) rectangle (2,.48);
    \foreach \c [count=\p from 0] in \statebits
      \node[font=\ttfamily\large] at (\p+.5,0) {\c};
   \end{scope}
 }
 \foreach \x/\inputbit in {0/0,8.5/0,17/1}{
   \draw[->,semithick] (\x+4.35,0)--node[above,font=\footnotesize]
     {$0\oplus\inputbit=\inputbit$} (\x+8.15,0);
   \draw[dbrust,very thick] (\x+11.65,-.33)--(\x+12.35,-.33);
 }
 \node at (5.95,-1.35) {One period};
 \node at (23.15,-1.35) {de Bruijn cycle};
 \foreach \c [count=\p from 0] in {0,0,0,1,0,0,1,1,0,1,0,1,1,1,1}
   \node[font=\ttfamily\large] at ({.35+.8*\p},-2.14) {\c};
 \draw[->,semithick] (12.27,-2.14)--node[above] {insert $0$} (16.03,-2.14);
 \filldraw[fill=dbrust!9,draw=dbrust,thick] (18.75,-2.59) rectangle ++(.8,.90);
 \foreach \c [count=\p from 0] in {0,0,0,0,1,0,0,1,1,0,1,0,1,1,1,1}
   \node[font=\ttfamily\large] at ({16.75+.8*\p},-2.14) {\c};
\end{tikzpicture}
\caption{The recurrence $s_{j+4}=s_j+s_{j+1}\pmod 2$ starting from $0001$.
Each step drops the first bit and appends the sum modulo two of the
boxed bits. The appended bit is underlined. Reading the first bit of
each of the $15$ states gives one period. Inserting a zero after $000$
adds the missing state $0000$ and gives $T_1$.}\label{fig:lfsr}
\end{figure}

Let $K=\F_{2^k}$ be the field of $n$ elements. We regard $K$ as a
$k$-dimensional vector space over $\F_2=\bits$. An element $\alpha$
of $K$ is \emph{primitive} if $1,\alpha,\ldots,\alpha^{n-2}$ are all
the nonzero elements of $K$. A binary polynomial of degree $k$ is
\emph{primitive} if it has a primitive element as a root.

\begin{theorem}\label{thm:explicit}
For all but an $O(1/\sqrt n)$ fraction of the primitive binary polynomials
$Z^k+\sum_{u=0}^{k-1}c_u Z^u$ of degree $k$, the LFSR of~\eqref{eq:lfsr}
started from any nonzero state, followed by the zero insertion, gives
a de Bruijn cycle with $\Nnp(T)=\Theta(nk)$ for every rotation $T$.
For all sufficiently large $k$, we can construct such a cycle
deterministically in $O(n)$ time on a word RAM with $\Theta(k)$-bit
words, including the time to choose the polynomial.
\end{theorem}

\subsection{Counting valid pairs in one period}

Let $\alpha$ be a primitive element that is a root of the polynomial
in Theorem~\ref{thm:explicit}. Fix a nonzero linear map
$\lambda:K\to\F_2$, e.g., a coordinate in a fixed basis. The sequence
$s_j=\lambda(\alpha^j)$ satisfies~\eqref{eq:lfsr}, as can be seen by
multiplying $\alpha^k=\sum_{u=0}^{k-1}c_u\alpha^u$ by $\alpha^j$
and applying $\lambda$. For $x=\alpha^j$, the bit at offset $u$
from step $j$ is $\lambda(x\alpha^u)$.

\begin{lemma}\label{lem:rank}
Let $D$ be a finite set of nonnegative integers. If the elements
$\alpha^u$, $u\in D$, are linearly independent over $\F_2$, then for
$x$ chosen uniformly at random from $K$, the bits $\lambda(x\alpha^u)$,
$u\in D$, are independent and uniformly distributed.
\end{lemma}
\begin{proof}
For any non-empty $D'\subseteq D$, the sum of the corresponding bits is
$\lambda(xy)$, where $y=\sum_{u\in D'}\alpha^u\ne0$. Since multiplication
by $y$ permutes $K$, this is a nonzero linear function of $x$. Hence
the map from $x$ to the $|D|$ bits has rank $|D|$, and each binary
string of length $|D|$ has $2^{k-|D|}$ preimages.
\end{proof}

The polynomial equation for $\alpha$ expresses each power of $\alpha$
as a linear combination of $1,\alpha,\ldots,\alpha^{k-1}$. Since $\alpha$
is primitive, these $k$ elements span $K$ and form a basis.
By Lemma~\ref{lem:rank} with $D=[0..k-1]$, the map from $x$ to the $k$
bits is a bijection. Only $x=0$ gives $0^k$. Thus, as $x=\alpha^j$
ranges over the nonzero elements of $K$, the register visits each
nonzero state once. Changing the initial nonzero state only rotates
the sequence.

In particular, $0^{k-1}$ occurs once, between two $1$'s. Replacing
$10^{k-1}1$ by $10^k1$ adds $0^k$ and preserves all old length-$k$
substrings. Indeed, no such substring spans the two flanking $1$'s,
so each affected substring is preserved by aligning it with the $1$
it contains.

Next let $x$ be uniform in $K$, including $0$. A window of length
$\ell_b>k$ cannot consist of independent uniform bits, since there
are only $2^k$ choices of $x$. By Lemma~\ref{lem:window}, it suffices to apply
Lemma~\ref{lem:rank} separately to the positions defining each event
$A_d$ or $H_{e,d}$. The offsets from the beginning of the window are
\begin{align*}
 A_d:\qquad & [0..b+1]\cup[d..d+b+1],\\
 H_{e,d}:\qquad & [1..b]\cup[e+1..e+b]\cup[d+1..d+b]
 \qquad(1\le e<d).
\end{align*}
Overlapping positions are counted only once. For instance, for
$k=176$ and $b=11$, the window has length $291$, but each event
involves at most $33$ positions.

Let $B=\lfloor k/16\rfloor$ and assume $B\ge8$. Suppose that for every
$8\le b\le B$ the powers of $\alpha$ indexed by each of the above
sets are linearly independent for all $d\in J_b$ and $1\le e<d$.
For each such $b$, Lemmas~\ref{lem:window} and~\ref{lem:rank} give
at least $\eta n$ choices of $x$ yielding a valid pair. Since the two
preceding bits agree for $x=0$, all these choices are nonzero and
correspond to distinct starting positions in the period of length $n-1$.

Inserting the zero affects only windows crossing the insertion point,
so we lose at most $\ell_b$ of these windows. Hence $W_b(C)\ge\eta n-\ell_b$
for the resulting de Bruijn cycle $C$. In any rotation $T$ of $C$,
at most another $\ell_b$ windows wrap around the end of $T$.
By~\eqref{eq:rotations} and $\sum_{b=8}^B\ell_b<2^{B+1}$, every such $T$ satisfies
\begin{equation}\label{eq:many}
 \Nnp(T)\ge \eta n(B-7)-2^{B+2}=\Omega(nk).
\end{equation}

\subsection{Counting the exceptional polynomials}\label{sec:bad}

For fixed $b$ there are $O(2^{2b})$ sets of offsets, each of size at
most $3b$. If independence fails for a set $D$, then $\alpha$ is a
root of $\sum_{u\in D'} Z^u$ for some non-empty $D'\subseteq D$. This
nonzero polynomial has degree less than $\ell_b\le2^b$ and hence at
most $2^b$ roots. Thus the number of elements of $K$ that fail at
least one of the independence tests is
\begin{equation}\label{eq:bad}
 O\left(\sum_{b=8}^{B} 2^{2b}\,2^{3b}\,2^b\right)
     = O(2^{6B})=O(n^{3/8}).
\end{equation}

The nonzero elements of $K$ form a cyclic group of order $M=n-1$.
Its $\varphi(M)$ generators are precisely the primitive elements,
where $\varphi(M)$ counts the integers in $[1..M]$ coprime to $M$.
Let $p_1<\cdots<p_r$ be the distinct prime divisors of $M$.
Then $p_i\ge i+1$ and $2^r\le M<2^k$, so $r<k$.
By the product formula for $\varphi$,
\[
 \frac{M}{\varphi(M)}
 =\prod_{i=1}^r\frac{p_i}{p_i-1}
 \le\prod_{i=1}^r\frac{i+1}{i}=r+1\le k.
\]
Thus at least $M/k$ elements are primitive. By~\eqref{eq:bad}, the fraction
of primitive elements that fail at least one test is
$O(kn^{3/8}/M)=O(n^{-5/8}\log n)=O(1/\sqrt n)$.

Each primitive element $\alpha$ determines a unique primitive polynomial
of degree $k$, since $1,\alpha,\ldots,\alpha^{k-1}$ form a basis.
Squaring preserves both primitivity and linear independence over $\F_2$.
Thus $\alpha,\alpha^2,\ldots,\alpha^{2^{k-1}}$ are primitive roots of
the same polynomial and give identical test results. They are distinct
since $\alpha$ has order $2^k-1$ and the exponents are distinct modulo
$2^k-1$. Each primitive polynomial therefore accounts for exactly $k$
primitive elements. The same fraction bound holds for primitive
polynomials, proving the first part of Theorem~\ref{thm:explicit}
by~\eqref{eq:many}.

\subsection{Computing the polynomial and the sequence}

We first find a primitive element $\gamma$. For sufficiently large $k$,
one of its powers passes all the independence tests.

\paragraph*{Finding a primitive element.}
For $k=1$ we output $01$. Otherwise, we construct an irreducible
binary polynomial of degree $k$ in deterministic $\poly(k)$
time~\cite{shoup}. We represent $K$ by remainders modulo this polynomial.
Each field operation takes $\poly(k)$ time. We factor $M$ by trial division.

Let $E$ be the span of any $\lfloor k/2\rfloor+1$ basis vectors.
For nonzero $y\in K$, the subspace $yE=\{yx:x\in E\}$ has the same
dimension as $E$. Since $\dim E+\dim(yE)>k$, they share a nonzero
element $z=yx$. Thus $y=z/x$ for some nonzero $x,z\in E$.

For each prime divisor $p$ of $M$, let $p^a$ be the largest power of
$p$ dividing $M$. We scan the $O(\sqrt n)$ nonzero elements of $E$
for an $x$ with $x^{M/p}\ne1$. If all satisfied $x^{M/p}=1$, so would
all their ratios, including a generator of the group, a contradiction.
The order of $x$ divides $M$ but not $M/p$, so it is divisible by $p^a$.
Thus $x^{M/p^a}$ has order $p^a$. The product of these elements has
order $M$ since their orders are pairwise coprime. This gives $\gamma$
in $O(\sqrt n\,\poly(k))$ time, including the factorization of $M$.

\paragraph*{Testing the candidates.}
We use a sieve to list the primes $q\le\sqrt n$ in increasing order
and discard those dividing $M$. The remaining primes give distinct
primitive elements $\gamma^q$. By the prime number theorem, even after discarding
fewer than $k$ primes, we have $\Omega(\sqrt n/k)$ candidates.
For sufficiently large $k$ this exceeds the bound in~\eqref{eq:bad}.

For each candidate $\alpha=\gamma^q$ and each of the $O(2^{2B})$
sets $D$ of offsets, we form a binary matrix. Its column for $u\in D$
is the coefficient vector of the remainder representing $\alpha^u$.
Each exponent fits in $k$ bits since $u<\ell_b\le 2^b\le 2^k$.
The matrix has $k$ rows and at most $3b$ columns. Thus repeated
squaring and Gaussian elimination take
$\poly(k)$ time per test. The total time is
$O(\sqrt n\,2^{2B}\,\poly(k))=O(n^{5/8}\,\poly(k))=o(n)$.
We choose the first candidate $\alpha$ passing all tests. If none
passes, we take $\alpha=\gamma$. This happens for only finitely many $k$.

\paragraph*{Generating the sequence.}
Gaussian elimination gives the coefficients of~\eqref{eq:lfsr} in
$\poly(k)$ time by expressing $\alpha^k$ in the basis
$1,\alpha,\ldots,\alpha^{k-1}$. We store them in a $k$-bit mask.
The mask and state each occupy $O(1)$ words. The next bit is the
parity of their bitwise AND. We tabulate parities of all
$\lceil k/2\rceil$-bit integers in $O(\sqrt n)$ time using the low bit
and the entry for the remaining bits. We split the AND into parts of
$\lfloor k/2\rfloor$ and $\lceil k/2\rceil$ bits. Two lookups and an
exclusive OR give the next bit. Shifting the state and appending this
bit take $O(1)$ time. We output a zero followed by the $n-1$ bits of
the period starting with $0^{k-1}1$ in $O(n)$ time.
This proves Theorem~\ref{thm:explicit}.

\section{Intermediate MCR counts in de Bruijn sequences}\label{sec:between}

We transform one binary de Bruijn cycle into another of the same
order. Each step changes the MCR count by only $O(n)$.

\begin{lemma}\label{lem:path}
Let $U$ and $V$ be binary de Bruijn sequences of order $k$ and
let $m$ satisfy $N(U)\le m\le N(V)$. There is a binary de Bruijn
cycle of order $k$ such that every rotation $T$ satisfies
\[
 |N(T)-m|=O(n)\qquad\text{and}\qquad |\Nnp(T)-m|=O(n).
\]
\end{lemma}
\begin{proof}
We transform the cycle of $U$ into
that of $V$ by \emph{cross-joins}~\cite{ms,alhakim}. Let $f$ and
$f'$ be the feedback functions in~\eqref{eq:perm} for the current and
target cycles, respectively. If $f\ne f'$, choose $v$ with
$f(v)\ne f'(v)$. Changing $f(v)$ exchanges the successors of $0v$ and
$1v$, producing two cycles.

Since the target is a single cycle, it has an edge from a state $aw$
in one of these cycles to a state in the other. Thus the current and
target feedback bits at $w$ differ. They now agree at $v$, so $w\ne v$.
The target successor of $aw$ is the current successor of $(1-a)w$.
Hence $0w$ and $1w$ are in different cycles. Exchanging their successors joins
the two cycles.
Each cross-join therefore reduces the number of disagreements with $f'$
by two, and repeating the operation gives the target cycle.

A cross-join changes four outgoing edges. Removing them divides the
cyclic list of states into four paths. Reading the first bit of each
state shows that rejoining the paths permutes four substrings of the
cyclic string.

Figure~\ref{fig:join} shows a cross-join on $F_4=T_1$.
Reading the first bits along path $A$ from position $11$ of $T_1$ gives
$T_1[11..16]T_1[1..3]$. The paths $A$ and $C$ end at states $0010$ and $1010$,
respectively,
and $B$ and $D$ end at $1101$ and $0101$. Thus changing $f(010)$
exchanges the successors of the last states of $A$ and $C$, and
changing $f(101)$ does the same for $B$ and $D$. The first exchange
gives two cycles, $AD$ and $BC$. The second joins them into $ADCB$.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=stealth,
  pathnode/.style={circle,draw=dbblue,fill=dbblue!7,inner sep=0pt,
                   minimum size=6.6mm},
  edge/.style={->,semithick,shorten >=1.2pt,shorten <=1.2pt},
  changed/.style={edge,dbrust,very thick}]
 \foreach \panel/\x in {1/0,2/5.35,3/10.7}{
   \begin{scope}[shift={(\x,0)}]
    \node[pathnode] (A\panel) at (0,1.65) {$A$};
    \node[pathnode] (B\panel) at (2.25,1.65) {$B$};
    \node[pathnode] (C\panel) at (2.25,0) {$C$};
    \node[pathnode] (D\panel) at (0,0) {$D$};
   \end{scope}
 }
 \draw[edge] (A1)--(B1);
 \draw[edge] (B1)--(C1);
 \draw[edge] (C1)--(D1);
 \draw[edge] (D1)--(A1);
 \draw[changed] (A2) to[bend right=29] (D2);
 \draw[edge] (D2) to[bend right=29] (A2);
 \draw[changed] (C2) to[bend right=29] (B2);
 \draw[edge] (B2) to[bend right=29] (C2);
 \draw[edge] (A3)--(D3);
 \draw[changed] (D3)--(C3);
 \draw[edge] (C3)--(B3);
 \draw[changed] (B3)--(A3);
 \foreach \x/\word in {0/010,5.35/101}
   \draw[->,thick] (\x+2.81,.825)--node[above] {flip $f(\mathtt{\word})$}
                   (\x+4.79,.825);
 \node at (1.125,-.80) {$ABCD$};
 \node at (6.475,-.80) {$AD\quad BC$};
 \node at (11.825,-.80) {$ADCB$};
 \node at (6.475,-1.50) {$A=\mathtt{101111000}\qquad
    B=\mathtt{01001}\qquad C=\mathtt{1}\qquad D=\mathtt{0}$};
\end{tikzpicture}
\caption{A cross-join on $F_4$. Each node represents a path. Reading
the first bit of each state along the path gives the indicated substring.
Bold arrows mark the new edges. Starting at state $0000$, the resulting
cycle gives the string $\mathtt{0000101001101111}$.}\label{fig:join}
\end{figure}

Reading both cycles from the start of the same path gives two strings
that differ by a permutation of four substrings. By Lemma~\ref{lem:gap},
their MCR counts differ by $O(n)$. Rotating either string changes its
count by only $O(n)$. Thus we may choose any rotation after each
cross-join and finish with a rotation to $V$ if needed.

Consider the first string in this sequence with at least $m$ MCRs.
If it is $U$, then $N(U)=m$. Otherwise the preceding string has fewer
than $m$ MCRs, so the chosen string has at most $m+O(n)$ MCRs.
Lemma~\ref{lem:gap} gives the same additive error for every rotation of
this cycle, and~\eqref{eq:runs} gives it for $\Nnp$ as well.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $U$ and $V$ minimize and maximize $N$, respectively, among all
binary de Bruijn sequences of order $k$. Such sequences exist since
this family is finite and contains $F_k$. By Theorem~\ref{thm:least}
and $\Nnp\le N$, the minimum of each count is $\Theta(n\log k)$.
The upper bound $N(T)\le n(k-1)$ from Section~\ref{sec:pairs}
and Theorem~\ref{thm:explicit} give a maximum of $\Theta(nk)$ for each count.
Applying Lemma~\ref{lem:path} to $U$ and $V$ proves the additive bounds.
Since $m\ge N(U)=\Omega(n\log k)$, the additive error is $o(m)$
throughout the interval $[N(U),N(V)]$.
\end{proof}

The constructions in Theorems~\ref{thm:least} and~\ref{thm:explicit}
attain the two asymptotic bounds in linear time. Given $k$ and an integer
$m$ between the minimum and maximum MCR counts among binary de Bruijn
sequences of order $k$, can we construct a binary de Bruijn cycle of
order $k$ satisfying the additive bounds of Theorem~\ref{thm:main} in $O(n)$ time?

\paragraph*{Use of AI.}
The author directed the research and used ChatGPT (OpenAI) to develop
the proofs, prepare and revise the manuscript, and formalize the main
mathematical results. Lean~4 checked the formal proofs, which depend
only on its standard axioms. The verification does not cover the word RAM
implementation of the algorithm in Theorem~\ref{thm:explicit} or its
running time. Claude (Anthropic) provided feedback on an earlier draft.
The author takes full responsibility for the contents of this paper.
\clearpage
\appendix
\section{Repetition and compressibility}\label{app:compression}

The de Bruijn sequences of Theorems~\ref{thm:least} and~\ref{thm:explicit}
can have the same number of distinct substrings of each length,
even after repetition.

Let $C$ be a binary de Bruijn cycle of order $k\ge3$ and let $n=2^k$.
Let $T$ be the rotation of $C$ starting with $0^k$. For $L\ge n$, let $S$ be the prefix of
length $L$ of the infinite repetition $TTT\cdots$. Let $d_j(S)$ denote the
number of distinct
substrings of length $j$ in $S$, and let
$\delta(S)=\max_{1\le j\le L}d_j(S)/j$~\cite{kociumaka2023compressibility}.
Let $z(S)$ be the number of LZ77 phrases with self-references and $r(S)$
the number of runs in the Burrows--Wheeler transform (BWT) of $S\$$,
where $\$$ is a unique smallest endmarker. A BWT run is a maximal
block of equal characters, possibly of length one.

\begin{proposition}\label{prop:db-compression}
For $1\le j\le L$ we have $d_j(S)=\min\{2^j,n,L-j+1\}$. Moreover,
\[
 \delta(S)=\frac{\min\{n,L-k+1\}}{k},\qquad z(S)=\Theta(n/k),\qquad r(S)=\Theta(n).
\]
Let $g$ be any function with $\log k\le g(k)\le k$. If $T$ has
$\Theta(ng(k))$ MCRs, then $S$ has $\Theta(Lg(k))$ MCRs.
The same holds for non-periodic MCRs.
\end{proposition}
\begin{proof}
For $j<k$, every binary string $X$ of length $j$ occurs in $T$. Indeed,
$X1$ occurs in $C$ and cannot wrap around the end of $T$ since
$T$ starts with $0^k$. For $j\ge k$, two substrings of
length $j$ are equal exactly when their starting positions are congruent
modulo $n$, by the de Bruijn property. This proves the formula for
$d_j$. If $L\ge n+k-1$, the formula holds for any rotation $T$ of $C$
since all $n$ length-$k$ substrings of $C$ occur in $S$.
The formula for $\delta$ holds for every rotation $T$ and every $L\ge n$.
Indeed, $d_j(S)/j\le2^{k-1}/(k-1)\le(n-k+1)/k$ for
$j<k$, and the ratio is nonincreasing for $j\ge k$.

Each LZ77 phrase is the longest prefix of the remaining suffix with an
earlier occurrence, possibly overlapping, or a new character. No phrase
starting in the first copy of $T$ has length at least $k$, so
$z(S)\ge n/(k-1)$. Let $t=\lfloor k/2\rfloor$. Among phrases starting in
the first copy, at most $2^t$ have length less than $t$ with at least
$t$ characters remaining at their start. Otherwise the length-$t$ substrings
at two such
starts would coincide, contradicting greediness. At most
$t$ starts are closer to the end of $S$, and at most $n/t+1$ phrases of
length at least $t$ start in the first copy. The rest of $S$, if any,
can be copied in one phrase at distance $n$.

The BWT lists the characters preceding the suffixes of $S\$$ in
lexicographic order, taking $\$$ for the first position. For each
$X\in\bits^{k-1}$ the suffixes beginning with $X$ form an interval.
Except for at most $k-1$ choices of $X$, both $0X$ and $1X$ occur in
$T$, so the interval contains a run boundary. Thus $r(S)\ge n/2-k+2$,
as in the cyclic case~\cite{mantaci}. Conversely, group suffixes with at
least $k$ binary characters by their first $k$ characters. In each of the
$n$ possible groups the preceding character is fixed, except at the start
of $S$. Inserting the $k$ remaining suffixes adds at most $2k$ runs.

Let $Q\in\{N,\Nnp\}$. Each complete copy of $T$ preserves all MCRs
strictly inside $T$, so $Q(S)\ge\lfloor L/n\rfloor(Q(T)-2n)$. At most
$L$ MCRs end at position $L$. Each complete or partial copy contains
at most $Q(T)$ other MCRs of the type counted by $Q$, since every
one-character extension available in $T$ is also available in $S$. By
Lemma~\ref{lem:gap},
$O(n)$ MCRs with longest border length $b<k$ cross each boundary.
For $b\ge k$ the two occurrences of the longest border start at positions
congruent modulo $n$. Since we excluded MCRs ending at $L$, both have
a following character. These characters agree, contradicting right-maximality.
Hence $Q(S)\le\lceil L/n\rceil Q(T)+O(L)$. Since $g(k)\ge\log k$,
the two bounds give $Q(S)=\Theta(Lg(k))$.
\end{proof}

For fixed $0<c<1$, take $k=\lfloor c\log L\rfloor$. Given $k,L$, we can
repeat the FKM and LFSR constructions of Theorems~\ref{thm:least}
and~\ref{thm:explicit} from $0^k$ in deterministic $O(L)$ time. The two
strings have $\Theta(L\log\log L)$ and $\Theta(L\log L)$ MCRs, respectively.
They have identical $d_j$ for every $j$. Both satisfy
$\delta=\Theta(L^c/\log L)$, $z=\Theta(L^c/\log L)$ and $r=\Theta(L^c)$.
\end{document}